\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={The sharp commutator bound for almost homogeneous length functions on groups},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\scl}{\operatorname{scl}}

\begin{document}
\title[The sharp commutator bound]{The sharp commutator bound for almost homogeneous length functions on groups}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 28, 2026}
\thanks{\textbf{AI disclosure.} AI systems generated the proofs, code and text under the contributor's supervision.
OpenAI Codex wrote the earlier note on translations.
Anthropic's Claude found the sharp bound and the quasimorphism representation, developed the metric application and wrote the first manuscript and Lean proofs.
Codex reviewed and revised the paper, supplied the quadratic estimate and the example attaining equality, improved the metric bounds and completed the Lean proof of Theorem \ref{thm:sharp}.
Both systems searched the literature.
The paper has not been independently refereed.}

\begin{abstract}
    Let $\ell$ be a real function on a group satisfying $\ell(xy)\le\ell(x)+\ell(y)$ and $\ell(x^2)\ge2\ell(x)-c$.
    We improve the commutator bound of Polymath from $5c$ to $2c$.
    With an additive error $k\ge0$ in the triangle inequality the sharp bound is $2c+k$.
    We verify the bounds and explicit examples attaining them in Lean.
    For $k=0$ the homogenization of $\ell$ is the pointwise maximum of the homogeneous quasimorphisms dominated by $\ell$.
    Each has defect at most $c$.
    For symmetric $\ell$ we obtain a homogeneous quasimorphism into a Banach space whose norm differs from $\ell$ by at most $c$.
    We use this to characterize real Banach spaces by groups of isometries of bounded displacement and give a version with additive errors.
\end{abstract}

\maketitle

\section{Introduction}

Let $G$ be a group and let $\ell:G\to\R$ satisfy, for a constant $c$ and all $x,y\in G$,
\begin{align}
    \ell(xy)&\le\ell(x)+\ell(y),\label{eq:tri}\\
    \ell(x^2)&\ge2\ell(x)-c.\label{eq:dbl}
\end{align}
We call such a function \emph{$c$-homogeneous}.
Symmetry is not assumed and negative values are allowed.
Taking $x=y=e$ we get $0\le\ell(e)\le c$.
We write $[x,y]=xyx^{-1}y^{-1}$.

Polymath \cite[Proposition 2.1]{Pol2018} proved that $\ell([x,y])\le5c$.
In particular, when $c=0$ and $\ell$ is a length function in the usual sense, symmetric and strictly positive off the identity, the group is abelian.
Polymath also proved that such a length is the pullback of a Banach space norm under a homomorphism.
They suggested that the factor $5$ could be improved.
In the discussion of the project, Khare \cite{Tao2017} asked for the optimal constants, including the case of an additive error in the triangle inequality.

\begin{theorem}\label{thm:sharp}
    If $\ell$ is $c$-homogeneous, then
    $$
        \ell([x,y])\le2c\qquad(x,y\in G).
    $$
    More generally, if \eqref{eq:tri} is replaced by $\ell(xy)\le\ell(x)+\ell(y)+k$ with $k\ge0$, then $\ell([x,y])\le2c+k$.
    For every $c,k\ge0$ equality is attained by a nonnegative, symmetric, conjugation-invariant function with $\ell(e)=0$.
    For $c>0$ it can also be required that $\ell(g)\ge c$ whenever $g\ne e$.
\end{theorem}

The second bound improves $5c+4k$ in \cite[Remark 2.5]{Pol2018}.
The key observation is that any finite upper bound $S$ on commutators gives the bound $S/2+c$ when $k=0$.
Indeed, $[x,y]^{2n}$ is a product of $n+1$ commutators.
We include a short derivation of finiteness from the recurrence of Polymath.

The second result describes all $c$-homogeneous functions.
Recall that $\varphi:G\to\R$ is a \emph{quasimorphism} if its defect
$$
    D(\varphi)=\sup_{x,y\in G}|\varphi(xy)-\varphi(x)-\varphi(y)|
$$
is finite, and that $\varphi$ is \emph{homogeneous} if $\varphi(x^n)=n\varphi(x)$ for $n\in\Z$.
The \emph{homogenization} of $\ell$ is $\ell_\infty(x)=\lim_n\ell(x^n)/n$.

\begin{theorem}\label{thm:dual}
    Let $\ell$ be $c$-homogeneous and let $K$ be the set of all homogeneous quasimorphisms $\varphi$ with $\varphi\le\ell$.
    Then $K$ is nonempty, convex and compact for pointwise convergence, each $\varphi\in K$ has $D(\varphi)\le c$, and
    \begin{equation}\label{eq:max}
        \ell(x)-c\le\ell_\infty(x)=\max_{\varphi\in K}\varphi(x)\le\ell(x)\qquad(x\in G).
    \end{equation}
    Conversely, if $K$ is a nonempty pointwise bounded set of homogeneous quasimorphisms with $D(\varphi)\le c$, then $\sup_{\varphi\in K}\varphi+c$ is $c$-homogeneous.
\end{theorem}

So the homogenizations of $c$-homogeneous functions are exactly the pointwise bounded suprema of homogeneous quasimorphisms of defect at most $c$, with the same constant $c$ on both sides.
For symmetric functions we can use norms.
Homogeneous quasimorphisms with values in a Banach space $B$, and their defects, are defined as above with the norm in place of the absolute value.

\begin{corollary}\label{cor:norm}
    Let $\ell$ be $c$-homogeneous and $\ell(x^{-1})=\ell(x)$.
    There are a real Banach space $B$ and a homogeneous quasimorphism $F:G\to B$ with $D(F)\le c$ and
    $$
        \ell(x)-c\le\|F(x)\|\le\ell(x)\qquad(x\in G).
    $$
    Both the defect bound and the error bound are sharp even for lengths inducing bi-invariant metrics.
\end{corollary}

For symmetric $\ell$, Polymath \cite[Theorem 4.4]{Pol2018} obtained an approximation by the norm of a \emph{homomorphism} when stable commutator length $\scl$ vanishes on $[G,G]$.
We give the precise role of symmetry in Remark \ref{rem:sym}.
The condition on $\scl$ is necessary if the approximation by homomorphisms is to hold for every symmetric $\ell$.

\begin{corollary}\label{cor:scl}
    For a group $G$ the following are equivalent.
    \begin{enumerate}
        \item[(a)] $\scl$ vanishes on $[G,G]$.
        \item[(b)] For every symmetric $\ell$ on $G$ which is $c$-homogeneous for some $c$, there is a homomorphism $h$ from $G$ to a real Banach space such that $\ell-\|h\|$ is bounded.
    \end{enumerate}
\end{corollary}

The last result is an application to metric spaces.
Let $X$ be a metric space.
For a surjective isometry $T$ of $X$ put
$$
    |T|=\sup_{x\in X}d(Tx,x).
$$
The isometries with $|T|<\infty$ form a group, and $|T^2|\le2|T|$.
In a Banach space they are the translations, by the Mazur--Ulam theorem \cite{MaUl1932}, and $|T^2|=2|T|$.
No algebraic structure on $X$ is assumed in the following statement.

\begin{theorem}\label{thm:banach}
    Let $X$ be a complete metric space and $o\in X$.
    The following are equivalent.
    \begin{enumerate}
        \item[(a)] $X$ is isometric to a real Banach space.
        \item[(b)] There is a group $G$ of surjective isometries of $X$ with $|T^2|=2|T|<\infty$ for $T\in G$, such that $\{T^2o:T\in G\}$ is dense in $X$.
    \end{enumerate}
    The isometry in \textup{(a)} can be chosen so that $o$ corresponds to $0$ and $G$ acts by translations.
\end{theorem}

In Section \ref{sec:metric} we prove this together with a version with additive errors, Theorem \ref{thm:rough}.
There $X$ admits a rough isometry to a Banach space $B$ determined by $X$ up to linear isometry.

\subsection*{Related work}
For homogeneous quasimorphisms, Bavard \cite{Ba1991} proved that $D(\varphi)=\sup_{x,y}|\varphi([x,y])|$.
We use the commutator identity from his proof, as recorded in \cite[Lemma 2.24]{Cal2009}.
Culler \cite[Example 2.6]{Cu1981} computed the commutator length of $[x,y]^n$ in the free group on $x,y$ as $\lfloor n/2\rfloor+1$ for $n\ge1$.
Our use of the Hahn--Banach theorem is related to the constructions of Calegari and Zhuang \cite[Section 3.5]{CaZh2011} for stable word length and Kawasaki \cite[Section 2]{Kaw2017} for conjugation-invariant norms.
Here we allow asymmetric functions on arbitrary groups and retain the same constant in the defect estimate.
K\k{e}dra \cite{Ked2023} relates Lipschitz functions for bi-invariant word metrics to partial quasimorphisms.

Andalafte and Blumenthal \cite[Theorem 6.2]{AnBl1964} give a metric characterization using conditions on triples of points and midpoints.
Polymath \cite{Pol2018} observed that a metric space is isometric to an additive subgroup of a Banach space if and only if it has a group structure for which the metric is left-invariant and the length $d(e,x)$ is homogeneous.
In Theorem \ref{thm:banach} the group acts on $X$.
Density of the orbit of squares allows one to pass from an additive subgroup to the whole Banach space.

\section{Powers of commutators}\label{sec:sharp}

We first recall how to write powers of a commutator with few commutators.
The inverse and all conjugates of a commutator are commutators.
We write $C_n$ for the set of products of $n$ commutators, so $C_n^{-1}=C_n$ and $gC_ng^{-1}=C_n$.

\begin{lemma}\label{lem:power}
    Let $n\ge1$.
    For all $a,b,x,y\in G$ we have
    \begin{enumerate}
        \item[(a)] $a^{2n}b^{2n}(ab)^{-2n}\in C_n$,
        \item[(b)] $[x,y]^{2n}\in C_{n+1}$.
    \end{enumerate}
\end{lemma}

\begin{proof}
    We recall the induction for part (a) from the proof of \cite[Lemma 2.24]{Cal2009}.
    We have
    \begin{equation}\label{eq:shift}
        a^{2n}b^{2n}(ab)^{-2n}=a\big(a^{2n-1}b^{2n-1}(ba)^{-(2n-1)}\big)a^{-1},
    \end{equation}
    so it suffices to show that $a^{2n-1}b^{2n-1}(ba)^{-(2n-1)}\in C_n$.
    For $n=1$ this element is $[a,b]$.
    Assume the claim for some $n$ and all $a,b$.
    One checks directly that
    $$
        \big[a^{-2n+1}b^{-2n}a^{-2},\,ab^{-1}a^{2n-1}\big]
        =a\big(a^{-2n}b^{-2n}\,a^{-1}b^{-1}\,a^{2n+1}b^{2n+1}\big)a^{-1}.
    $$
    By \eqref{eq:shift} for $a^{-1},b^{-1}$ we have $a^{-2n}b^{-2n}=\gamma\,(a^{-1}b^{-1})^{2n}$ with $\gamma\in C_n$.
    Therefore $\gamma(a^{-1}b^{-1})^{2n+1}a^{2n+1}b^{2n+1}\in C_1$, and $(ba)^{-(2n+1)}a^{2n+1}b^{2n+1}\in C_{n+1}$.
    Conjugation gives the claim for $n+1$.

    For (b) put $a=x$ and $b=yx^{-1}y^{-1}$.
    Then $ab=[x,y]$ and
    $$
        a^{2n}b^{2n}=x^{2n}yx^{-2n}y^{-1}=[x^{2n},y].
    $$
    By (a) the element $[x,y]^{2n}$ is a product of an element of $C_n$ and the commutator $[x^{2n},y]$.
\end{proof}

Let $\ell$ be $c$-homogeneous.
Iterating \eqref{eq:dbl} we get $\ell(x^{2^m})\ge2^m\ell(x)-(2^m-1)c$, hence
\begin{equation}\label{eq:pow}
    \ell(x)\le2^{-m}\ell(x^{2^m})+c\qquad(m\ge0).
\end{equation}

\begin{proof}[Proof of Theorem \ref{thm:sharp}]
    Let $S$ be the supremum of $\ell$ over all commutators.
    Its finiteness follows from \cite[Proposition 2.1]{Pol2018}.
    We also give a direct verification below.
    Let $\kappa$ be a commutator and $m\ge1$.
    By Lemma \ref{lem:power}(b) with $2n=2^m$ the element $\kappa^{2^m}$ is a product of $2^{m-1}+1$ commutators.
    By \eqref{eq:pow} and \eqref{eq:tri}
    $$
        \ell(\kappa)\le\frac{(2^{m-1}+1)S}{2^m}+c .
    $$
    Letting $m\to\infty$ and taking the supremum over $\kappa$ we get $S\le S/2+c$, so $S\le2c$.

    If \eqref{eq:tri} holds with the additional term $k$, then $\ell+k$ satisfies \eqref{eq:tri}, and it satisfies \eqref{eq:dbl} with $c+k$ in place of $c$.
    Hence $\ell([x,y])+k\le2(c+k)$.

    For sharpness consider the group of increasing homeomorphisms $g$ of $\R$ satisfying $g(t+1)=g(t)+1$, with composition from right to left.
    Let
    $$
        N(g)=\min\{n\in\Z:n\ge0,\ |g(t)-t|\le n\ \text{for all }t\in\R\}.
    $$
    The displacement is continuous and periodic, so $N$ is finite.
    It is subadditive under composition, symmetric and zero only at the identity.
    Conjugation preserves $N$ because the inequalities $t-n\le g(t)\le t+n$ are preserved by any change of coordinates in the group.

    We have $N(g^2)\ge2N(g)-1$.
    Indeed, if $N(g)>0$, put $m=N(g)-1$ and choose $t$ with $|g(t)-t|>m$.
    If $g(t)>t+m$, then $g^2(t)>g(t+m)=g(t)+m>t+2m$.
    If $g(t)<t-m$, then $g^2(t)<g(t-m)=g(t)-m<t-2m$.
    Thus $N(g^2)>2m$.

    To exhibit a commutator, take the increasing piecewise affine map $h$ on $[0,1]$ interpolating $(0,0)$, $(1/4,7/8)$ and $(1,1)$, extended by $h(t+1)=h(t)+1$.
    Set
    $$
        f(t)=\tfrac38+h(t-\tfrac58),\qquad g(t)=h(t-\tfrac38).
    $$
    Then $gf(5/8)=0$ and $fg(5/8)=5/4$.
    Since $[f,g]gf=fg$, we have $[f,g](0)=5/4$.
    Thus $N([f,g])\ge2$, and the upper bound already proved for $c=1$ gives equality.

    For $c,k\ge0$ put $\ell(g)=\max\{0,(c+k)N(g)-k\}$.
    Before taking the maximum, the two inequalities with errors $k$ and $c$ follow directly from the inequalities for $N$.
    Taking the positive part preserves both inequalities because the errors are nonnegative.
    This gives $\ell([f,g])=2c+k$ with all the asserted properties.
\end{proof}

\subsection*{A direct verification of finiteness}
We include the argument used in the formal proof.
Gadgil \cite[Section 2]{Ga2019} describes how the recurrence arose for homogeneous, conjugation-invariant pseudolengths.
We use its version with an additive error and a quadratic bound in the first variable.
Fix $x,y\in G$, put $\kappa=[x,y]$ and $p(i,j)=\ell(x^i\kappa^j)$ for integers $i,j$ with $j\ge0$.
By \cite[Corollary 2.12]{Pol2018},
\begin{equation}\label{eq:rec}
    2p(i,j+1)\le p(i-1,j+1)+p(i+1,j)+4c .
\end{equation}
For completeness, conjugation increases $\ell$ by at most $c$, by applying \eqref{eq:pow} to $uzu^{-1}$ and using $(uzu^{-1})^n=uz^nu^{-1}$.
If $z=wa=u(bw^{-1})u^{-1}$, set $v_n=(wa)^nu(bw^{-1})^n$.
Then $v_{n+1}=w(av_nb)w^{-1}$, so
$$
    \ell(v_n)\le\ell(u)+n(\ell(a)+\ell(b)+c).
$$
Since $z^{2n}=v_nu^{-1}$, taking dyadic $n$ in \eqref{eq:pow} and passing to the limit gives $2\ell(z)\le\ell(a)+\ell(b)+3c$.
Apply this with $z=x^i\kappa^{j+1}$, $w=x$, $u=y$ and
$$
    a=x^{i-1}\kappa^{j+1},\qquad b=y^{-1}x^i\kappa^jxy .
$$
Here $b$ is conjugate to $x^{i+1}\kappa^j$, giving \eqref{eq:rec}.

To use the recurrence, put $M_j=\sup_{i\in\Z}(p(i,j)-i^2)$.
This is finite since $p(i,j)$ grows at most linearly in $|i|$ for fixed $j$.
Subtract $2i^2$ in \eqref{eq:rec} and use $(i-1)^2+(i+1)^2=2i^2+2$.
Taking the supremum gives
$$
    2M_{j+1}\le M_{j+1}+M_j+4c+2 .
$$
Thus $\ell(\kappa^j)\le M_0+j(4c+2)$.
Taking $j=2^m$ in \eqref{eq:pow} and letting $m\to\infty$ gives $\ell(\kappa)\le5c+2$, uniformly in $x,y$.
Replacing $i^2$ by $\varepsilon i^2$ and letting $\varepsilon\downarrow0$ also recovers the estimate $5c$.

The commutator length $\cl(x)$ of $x\in[G,G]$ is the least $n$ with $x\in C_n$, and $\scl(x)=\lim_n\cl(x^n)/n$.
In \cite[Proposition 4.3]{Pol2018} it is shown that $\ell(x)\le(5\scl(x)+1)c$.
The constant can again be replaced by the optimal one, now for each element separately.

\begin{corollary}\label{cor:cl}
    If $\ell$ is $c$-homogeneous, then $\ell(x)\le(2\scl(x)+1)c$ for $x\in[G,G]$.
    For each group $G$, each $x\in[G,G]$ and each $c>0$ there is a $c$-homogeneous $\ell$ with equality.
\end{corollary}

\begin{proof}
    For every $g\in[G,G]$ we have $\ell(g)\le2c\cl(g)+c$ by Theorem \ref{thm:sharp} and $\ell(e)\le c$.
    Apply this to $g=x^{2^m}$ in \eqref{eq:pow} and let $m\to\infty$.
    If $\scl(x)=0$, the constant function $\ell=c$ gives equality.
    If $\scl(x)>0$, then by \cite[Proposition 2.88]{Cal2009} there is a homogeneous quasimorphism $\varphi$ with $D(\varphi)>0$ and $\varphi(x)=2D(\varphi)\scl(x)$.
    Scale it so that $D(\varphi)=c$ and put $\ell=|\varphi|+c$.
    The defect inequality gives subadditivity, and homogeneity gives $\ell(g^2)=2\ell(g)-c$.
    This yields equality at $x$.
\end{proof}

\begin{remark}
    The ancillary file \texttt{E019Commutator.lean} verifies Lemma \ref{lem:power} and all of Theorem \ref{thm:sharp} in Lean 4 with Mathlib, including the recurrence, finiteness and the explicit examples.
    It also verifies the displacement estimate in Lemma \ref{lem:disp}.
    The remaining results are outside the formalization.
\end{remark}

\section{Quasimorphisms}\label{sec:quasi}

In this section we prove Theorem \ref{thm:dual} and its corollaries.
Let $\ell$ be $c$-homogeneous.
By \eqref{eq:tri} and Fekete's lemma the limit $\ell_\infty(x)$ exists.
It is finite, since $\ell(x^n)\ge\ell(e)-n\ell(x^{-1})$.
From \eqref{eq:tri} and \eqref{eq:pow} we get
\begin{equation}\label{eq:close}
    \ell-c\le\ell_\infty\le\ell .
\end{equation}

By Theorem \ref{thm:sharp}, neighbouring factors can be exchanged at a bounded cost.
Indeed, $ab=ba[a^{-1},b^{-1}]$, and a commutator can be moved to the end of a product by conjugation, so
\begin{equation}\label{eq:swap}
    \ell(uabv)\le\ell(ubav)+2c\qquad(u,v,a,b\in G).
\end{equation}

\begin{lemma}\label{lem:sublinear}
    Let $V$ be the real vector space with basis $\{[g]:g\in G\}$.
    There is a sublinear functional $P:V\to\R$ such that $P([g])=\ell_\infty(g)$, and for all $g,h\in G$ and $n\in\Z$
    $$
        P\big(\pm([g^n]-n[g])\big)\le0,\qquad P\big(\pm([g]+[h]-[gh])\big)\le c .
    $$
\end{lemma}

\begin{proof}
    Fix a linear order on $G$.
    For $v=\sum_gv_g[g]$ and $s>0$ let $w_s(v)=\prod_gg^{\lfloor sv_g\rfloor}$, where the finite product over the support of $v$ is taken in this order, and put
    $$
        P(v)=\limsup_{s\to\infty}\frac{\ell(w_s(v))}{s}.
    $$
    First, $P$ is finite.
    Indeed, for $z=w_s(v)$ and $A_g=\max\{|\ell(g)|,|\ell(g^{-1})|\}$, subadditivity gives
    $$
        \ell(e)-\ell(z^{-1})\le\ell(z),\qquad
        \max\{\ell(z),\ell(z^{-1})\}\le\ell(e)+\sum_g|\lfloor sv_g\rfloor|A_g.
    $$
    Reordering a fixed number of factors changes $\ell$ by a bounded amount independent of $s$, by \eqref{eq:swap} applied in both directions.
    This remains true for inserting or deleting a bounded number of factors from a fixed finite set.
    Move such factors to the end and use $\ell(z)-\ell(a^{-1})\le\ell(za)\le\ell(z)+\ell(a)$.
    Since $\lfloor s(\alpha+\beta)\rfloor-\lfloor s\alpha\rfloor-\lfloor s\beta\rfloor\in\{0,1\}$, the values of $\ell$ at $w_s(v+v')$ and $w_s(v)w_s(v')$ differ by a bounded amount.
    Hence $P(v+v')\le P(v)+P(v')$.
    Rescaling $s$ gives $P(tv)=tP(v)$ for $t>0$, and $P(0)=0$.
    By definition $P([g])=\ell_\infty(g)$.

    These observations also allow repeated basis vectors in an expression for $v$ to be treated separately.
    For $v=\pm([g^n]-n[g])$, combining the powers of $g$ after this separation leaves an exponent of absolute value at most $|n|+1$.
    So $P(v)=0$.
    For $v=[g]+[h]-[gh]$ take $s\ge2$ and $n=\lfloor s/2\rfloor$.
    Each exponent differs from the corresponding signed $2n$ by at most two, so we may replace $w_s(v)$ by $g^{2n}h^{2n}(gh)^{-2n}$ at bounded cost.
    By Lemma \ref{lem:power}(a) and Theorem \ref{thm:sharp} the value of $\ell$ there is at most $2cn$, so $P(v)\le c$.
    The element for $-v$ can be replaced by the inverse, which is also in $C_n$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:dual}]
    Let $x\in G$.
    By the Hahn--Banach theorem there is a linear functional $\Lambda\le P$ on $V$ with $\Lambda([x])=P([x])$.
    Put $\varphi(g)=\Lambda([g])$.
    By Lemma \ref{lem:sublinear} the function $\varphi$ is a homogeneous quasimorphism with $D(\varphi)\le c$.
    Moreover, $\varphi\le\ell_\infty\le\ell$ and $\varphi(x)=\ell_\infty(x)$.
    So $\varphi\in K$.
    On the other hand, for every $\varphi\in K$ we have $\varphi(x)=\varphi(x^n)/n\le\ell(x^n)/n$, so $\varphi\le\ell_\infty$.
    With \eqref{eq:close} this proves \eqref{eq:max}.

    To control the defect of every $\varphi\in K$, let $\Lambda_\varphi$ be its linear extension to $V$.
    For $v$ supported on $p\ge1$ elements,
    $$
        \left|\varphi(w_s(v))-\sum_g\lfloor sv_g\rfloor\varphi(g)\right|\le(p-1)D(\varphi).
    $$
    Divide by $s$ and use $\varphi\le\ell$ to obtain
    $$
        \Lambda_\varphi(v)\le\liminf_{s\to\infty}\frac{\ell(w_s(v))}{s}\le P(v).
    $$
    Applying Lemma \ref{lem:sublinear} to $\pm([g]+[h]-[gh])$ gives $D(\varphi)\le c$.
    In fact the limsup defining $P(v)$ is a limit.
    Hahn--Banach gives a linear functional dominated by $P$ with equality at $v$, and its restriction to the basis belongs to $K$ by the same argument as for $[x]$.

    The set $K$ is convex.
    Since $-\ell(x^{-1})\le\varphi(x)\le\ell(x)$ and the bound on the defect is uniform, $K$ is a closed subset of a product of compact intervals.

    For the converse let $\psi=\sup_{\varphi\in K}\varphi$, which is finite.
    Then $\psi(xy)\le\psi(x)+\psi(y)+c$ and $\psi(x^2)=2\psi(x)$.
    Hence $\psi+c$ satisfies \eqref{eq:tri} and \eqref{eq:dbl}, and its homogenization is $\psi$ since $\psi(x^n)=n\psi(x)$ for $n\ge1$.
\end{proof}

\begin{proof}[Proof of Corollary \ref{cor:norm}]
    If $\varphi\in K$, then $-\varphi(x)=\varphi(x^{-1})\le\ell(x)$, so $K=-K$.
    Let $F(x)=(\varphi(x))_{\varphi\in K}$ in the space $B=\ell^\infty(K)$ of bounded functions on $K$.
    Then $F$ is a homogeneous quasimorphism with $D(F)\le c$, and $\|F(x)\|=\max_{\varphi\in K}\varphi(x)=\ell_\infty(x)$.

    For sharpness take $\ell=cN$ with $c>0$ and $\kappa=[f,g]$ from the proof of Theorem \ref{thm:sharp}.
    We have $\ell(\kappa)=2c$, hence $\ell_\infty(\kappa)\ge c$ by \eqref{eq:close}.
    Lemma \ref{lem:power}(b) gives $\ell(\kappa^{2n})\le2c(n+1)$, so $\ell_\infty(\kappa)=c$.
    Any homogeneous quasimorphism $H$ whose norm is at bounded distance from $\ell$ has $\|H(x)\|=\ell_\infty(x)$ by taking powers.
    Thus the error at $\kappa$ is $c$.
    Also $H$ is conjugation-invariant, since $\|H(ux^nu^{-1})-H(x^n)\|\le2D(H)$ for every $n$.
    Applying the defect inequality to $(fgf^{-1})g^{-1}$ now gives $D(H)\ge\|H(\kappa)\|=c$.
\end{proof}

\begin{proof}[Proof of Corollary \ref{cor:scl}]
    Assume (a), and let $F$ be as in Corollary \ref{cor:norm}.
    By Bavard's duality theorem \cite[Theorem 2.70]{Cal2009} every $\varphi\in K$ is a homomorphism.
    So $F$ is a homomorphism.

    If (a) fails, choose $x\in[G,G]$ with $\scl(x)>0$.
    By the same duality theorem there is a homogeneous quasimorphism $\varphi$ with $\varphi(x)\ne0$.
    Then $\ell=|\varphi|+D(\varphi)$ is symmetric and $D(\varphi)$-homogeneous.
    Its values on $x^n$ are unbounded, whereas any homomorphism to a Banach space vanishes on every $x^n$.
\end{proof}

\begin{remark}\label{rem:sym}
    For a general $\ell$ the conclusion of Corollary \ref{cor:norm} holds exactly when $\ell_\infty$ is symmetric, equivalently when $\ell(x)-\ell(x^{-1})$ is bounded.
    Necessity follows by taking powers.
    For sufficiency, $\varphi\le\ell_\infty$ and symmetry of $\ell_\infty$ give $-\varphi\le\ell_\infty$, so that $K=-K$ as before.
    If $\scl$ vanishes on $[G,G]$, this is also the precise condition for approximation within bounded distance by the norm of a homomorphism.
    It is missing in the statement of \cite[Theorem 4.4]{Pol2018}.
    For instance, $\ell(n)=\max\{n,0\}$ on $\Z$ satisfies \eqref{eq:tri} and \eqref{eq:dbl} with $c=0$, yet its distance from every function $|n|\,\|h(1)\|$ is unbounded.
\end{remark}

\section{Metric spaces with many translations}\label{sec:metric}

Let $X$ be a metric space and let $G$ be a group of surjective isometries $T$ of $X$ with $|T|<\infty$.
The function $\ell(T)=|T|$ is symmetric and satisfies \eqref{eq:tri}.
It is invariant under conjugation, and $D(S,T)=|S^{-1}T|=\sup_xd(Sx,Tx)$ is a bi-invariant metric on $G$.
A map $f:X\to Y$ of metric spaces is a \emph{rough isometry} if $|d(f(x),f(y))-d(x,y)|$ is bounded on $X\times X$ and $\sup_{z\in Y}\operatorname{dist}(z,f(X))<\infty$.
Here distance to a set denotes the infimum, which need not be attained.

\begin{theorem}\label{thm:rough}
    Let $o\in X$ and $c,r\ge0$.
    Assume that $|T^2|\ge2|T|-c$ for $T\in G$, and that for every $x\in X$ there is $T\in G$ with $d(T^2o,x)\le r$.
    Then there are a real Banach space $B$ and a map $f:X\to B$ with $f(o)=0$ such that
    \begin{align*}
        d(x,y)-2c-2r &\le\|f(x)-f(y)\|\le d(x,y)+c+2r,\\
        \operatorname{dist}(b,f(X)) &\le 2c+r
    \end{align*}
    for all $x,y\in X$ and $b\in B$.
\end{theorem}

We begin with a comparison of $|T|$ and the displacement of $o$.

\begin{lemma}\label{lem:disp}
    Under the hypotheses of Theorem \ref{thm:rough} we have
    $$
        d(To,o)\le |T|\le d(To,o)+c\qquad(T\in G).
    $$
    For this comparison we may weaken the orbit assumption to the existence, for each $x\in X$, of $S\in G$ with $d(So,x)\le r$.
\end{lemma}

\begin{proof}
    Fix $x\in X$ and choose $S\in G$ with $d(So,x)\le r$.
    Since $TS=[T,S]ST$, Theorem \ref{thm:sharp} gives
    \begin{align*}
        d(Tx,x)&\le d(TSo,So)+2r\\
               &\le d(To,o)+|[T,S]|+2r\le d(To,o)+2c+2r .
    \end{align*}
    Taking the supremum and applying this preliminary estimate to $T^n$ gives
    $$
        |T^n|\le d(T^no,o)+2c+2r\le n\,d(To,o)+2c+2r.
    $$
    Now use \eqref{eq:pow} for $n=2^m$ and let $m\to\infty$.
    The lower bound is immediate.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:rough}]
    Let $F:G\to\ell^\infty(K)$ be the quasimorphism from Corollary \ref{cor:norm} for $\ell(T)=|T|$, and let $B$ be the closed linear span of $F(G)$.
    We claim that
    \begin{equation}\label{eq:F}
        |S^{-1}T|-2c\le\|F(S)-F(T)\|\le|S^{-1}T|\qquad(S,T\in G).
    \end{equation}
    The lower bound follows from $\|F(S^{-1}T)\|\ge|S^{-1}T|-c$ and $D(F)\le c$.
    For the upper bound we use that $D$ is bi-invariant.
    It gives $|S^{-n}T^n|\le n|S^{-1}T|$, so
    $$
        n\|F(S)-F(T)\|=\|F(S^{-n})+F(T^n)\|\le\|F(S^{-n}T^n)\|+c\le n|S^{-1}T|+c .
    $$
    We divide by $n$ and let $n\to\infty$.

    For $x\in X$ choose $S_x\in G$ with $d(S_xo,x)\le r$, taking $S_xo=x$ on the orbit $Go$ and $S_o=e$.
    Put $f(x)=F(S_x)$, so $f(o)=0$.
    Since $d(S_xo,S_yo)=d(S_x^{-1}S_yo,o)$, Lemma \ref{lem:disp} and \eqref{eq:F} give
    $$
        d(S_xo,S_yo)-2c\le\|f(x)-f(y)\|\le d(S_xo,S_yo)+c .
    $$
    As $|d(S_xo,S_yo)-d(x,y)|\le2r$, the estimate for $f$ follows.

    It remains to consider the image.
    Let $A=F(G)$ and $\rho=c+r$.
    For each $S\in G$ there is $T\in G$ with $d(T^2o,So)\le r$, so $|S^{-1}T^2|\le\rho$ by Lemma \ref{lem:disp}, and $\|F(S)-2F(T)\|\le\rho$ by \eqref{eq:F}.
    Thus for each $a\in A$ there is $a'\in A$ with $\|a/2-a'\|\le\rho/2$.
    By induction, for each $a\in A$ and $j\ge0$ there is $a_j\in A$ with
    \begin{equation}\label{eq:half}
        \|2^{-j}a-a_j\|\le(1-2^{-j})\rho .
    \end{equation}
    Vectors of the form $b=2^{-i}\sum_{q=1}^{p}m_qF(T_q)$ with integers $i\ge0$, $p\ge1$ and $m_q\in\Z$ are dense in $B$.
    For such $b$ and $j\ge0$ we have
    $$
        2^{i+j}b=\sum_{q=1}^{p}F\big(T_q^{2^jm_q}\big),
    $$
    and this differs from $F\big(\prod_qT_q^{2^jm_q}\big)\in A$ by at most $(p-1)c$.
    By \eqref{eq:half} the distance of $b$ from $A$ is at most $2^{-i-j}(p-1)c+\rho$, for every $j$.
    By continuity of the distance function, $\operatorname{dist}(b,A)\le\rho$ for all $b\in B$.

    Finally, let $S\in G$ and $x=So$.
    Here $S_xo=So$, so $\|f(x)-F(S)\|\le|S_x^{-1}S|\le c$ by \eqref{eq:F} and Lemma \ref{lem:disp}.
    Hence $\operatorname{dist}(b,f(X))\le\rho+c=2c+r$ for every $b\in B$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:banach}]
    If $X$ is a Banach space and $o\in X$, we take for $G$ the group of translations $\tau_v(x)=x+v$.
    Then $|\tau_v^2|=2\|v\|=2|\tau_v|$ and $\tau_{v/2}^2o=o+v$.

    Assume (b).
    The hypotheses of Theorem \ref{thm:rough} hold with $c=0$ and every $r>0$.
    The map $F$ does not depend on $r$, and it is a homomorphism because $D(F)=0$.
    Lemma \ref{lem:disp} gives $|T|=d(To,o)$, and the estimate $\operatorname{dist}(b,F(G))\le r$ for every $r>0$ shows that $F(G)$ is dense in $B$.
    With \eqref{eq:F} this gives
    $$
        \|F(S)-F(T)\|=|S^{-1}T|=d(So,To).
    $$
    So $So\mapsto F(S)$ is a well-defined isometry of the dense set $Go$ onto the dense set $F(G)$.
    Since $X$ and $B$ are complete, it extends to an isometry $f$ of $X$ onto $B$ with $f(o)=0$.
    Finally, $f(TSo)=F(T)+f(So)$, so $T$ acts as the translation by $F(T)$.
\end{proof}

The density of $\{T^2o\}$ cannot be replaced by the condition that $G$ is transitive and $X$ is geodesic.

\begin{example}
    Let $X$ be the set of integer-valued functions in $L^1[0,1]$ with the metric of $L^1$, and let $G$ be the group of translations of $X$ by its elements.
    Then $X$ is complete, $G$ is transitive and $|T^2|=2|T|$ for $T\in G$.
    Indeed, an $L^1$ limit of such functions is integer-valued almost everywhere by passage to a subsequence.
    For $u,v\in X$ put $w_t=u+(v-u)\mathbf 1_{[0,t]}$ and $s(t)=\int_0^t|v-u|$.
    Then $d(w_t,w_{t'})=|s(t)-s(t')|$ and $s$ maps $[0,1]$ continuously onto $[0,d(u,v)]$.
    Thus $s(t)\mapsto w_t$ is a geodesic, even if $s$ has constant intervals.
    But $X$ is not isometric to a Banach space $E$.
    Otherwise $G$ would correspond to a group of isometries of $E$ of bounded displacement which acts simply transitively.
    By the Mazur--Ulam theorem this would be the group of all translations of $E$, which is divisible.
    The group $G$ is not divisible, because $\mathbf 1$ is not of the form $2u$ with $u\in X$.
\end{example}

The Banach space in Theorem \ref{thm:rough} depends only on the metric space $X$, and it determines the rough symmetries of $X$.
Two maps into a metric space are \emph{close} if their distance is bounded.
The classes of rough isometries $X\to X$ modulo closeness form a group $\mathrm{RI}(X)$ under composition.

\begin{proposition}\label{prop:ri}
    Let $X$ be a metric space and let $f:X\to B$ and $f':X\to B'$ be rough isometries to real Banach spaces.
    \begin{enumerate}
        \item[(a)] There is exactly one surjective linear isometry $U:B\to B'$ such that $f'$ is close to $Uf$.
        \item[(b)] The group $\mathrm{RI}(X)$ is isomorphic to the group of surjective linear isometries of $B$.
    \end{enumerate}
\end{proposition}

\begin{proof}
    Choose $g:B\to X$ with $\|fg(b)-b\|$ uniformly bounded.
    The distance estimate for $f$ shows that $gf$ is close to the identity and $g$ is a rough isometry.
    Any two such choices are close.
    Then $f'g:B\to B'$ is a rough isometry, and so is $f'g-f'g(0)$.
    By the theorem of \v Semrl and V\"ais\"al\"a \cite[Theorem 3.5]{SeVa2003} the latter is close to a surjective linear isometry $U$.
    So $f'$ is close to $Uf$.
    If $U'$ is another such isometry, then $U-U'$ is uniformly bounded on $f(X)$ and hence on $B$, by coarse density and the Lipschitz bound $2$.
    Applying this to multiples of each vector gives $U=U'$.

    For (b) we apply (a) to $f$ and $f'=f\alpha$ for a rough isometry $\alpha$ of $X$.
    It gives a surjective linear isometry $U_\alpha$ of $B$ such that $f\alpha$ is close to $U_\alpha f$.
    By uniqueness $\alpha\mapsto U_\alpha$ is a homomorphism, and it depends only on the class of $\alpha$.
    If $U_\alpha=I$, then $f\alpha$ is close to $f$, so $\alpha$ is close to the identity.
    For a surjective linear isometry $U$ the map $gUf$ is a rough isometry of $X$ which is mapped to $U$.
\end{proof}

For example, two spaces as in Theorem \ref{thm:rough} are roughly isometric if and only if their Banach spaces are linearly isometric.


\begin{thebibliography}{99}
    \raggedright
    \bibitem{AnBl1964} E. Z. Andalafte and L. M. Blumenthal, {\it Metric characterizations of Banach and Euclidean spaces}, Fund. Math. {\bf 55} (1964), 23--55.

    \bibitem{Ba1991} C. Bavard, {\it Longueur stable des commutateurs}, Enseign. Math. (2) {\bf 37} (1991), 109--150.

    \bibitem{Cal2009} D. Calegari, {\it scl}, MSJ Memoirs {\bf 20}, Mathematical Society of Japan, Tokyo, 2009.

    \bibitem{CaZh2011} D. Calegari and D. Zhuang, {\it Stable W-length}, in Topology and geometry in dimension three, Contemp. Math. {\bf 560}, Amer. Math. Soc., Providence, RI, 2011, 145--169. arXiv:1008.2219.

    \bibitem{Cu1981} M. Culler, {\it Using surfaces to solve equations in free groups}, Topology {\bf 20} (1981), 133--145.

    \bibitem{Ga2019} S. Gadgil, {\it Homogeneous length functions on groups: intertwined computer \& human proofs}, arXiv:1904.05214v1 (2019).

    \bibitem{Kaw2017} M. Kawasaki, {\it Bavard's duality theorem on conjugation-invariant norms}, Pacific J. Math. {\bf 288} (2017), 157--170. arXiv:1606.01961.

    \bibitem{Ked2023} J. K\k{e}dra, {\it On Lipschitz functions on groups equipped with conjugation-invariant norms}, Colloq. Math. {\bf 174} (2023), no. 1, 89--99. arXiv:2204.09373.

    \bibitem{MaUl1932} S. Mazur and S. Ulam, {\it Sur les transformations isom\'etriques d'espaces vectoriels norm\'es}, C. R. Acad. Sci. Paris {\bf 194} (1932), 946--948.

    \bibitem{Pol2018} D. H. J. Polymath, {\it Homogeneous length functions on groups}, Algebra Number Theory {\bf 12} (2018), no. 7, 1773--1786. arXiv:1801.03908.

    \bibitem{SeVa2003} P. \v Semrl and J. V\"ais\"al\"a, {\it Nonsurjective nearisometries of Banach spaces}, J. Funct. Anal. {\bf 198} (2003), no. 1, 268--278. arXiv:math/0112294.

    \bibitem{Tao2017} A. Khare, comment of January 4, 2018 on T. Tao, {\it Metrics of linear growth -- the solution}, December 21, 2017, \url{https://terrytao.wordpress.com/2017/12/21/metrics-of-linear-growth-the-solution/}.
\end{thebibliography}
\end{document}